\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,booktabs,fancyhdr,tikz}
\definecolor{ink}{HTML}{152C40}
\definecolor{sea}{HTML}{00675E}
\definecolor{soft}{HTML}{EAF5F1}
\definecolor{clay}{HTML}{AF4B29}
\definecolor{mute}{HTML}{485D72}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\newcommand{\mytitle}{Counting circuit double covers of cubic graphs of girth at least seven}
\newcommand{\byline}{Ran Liang}
\hypersetup{pdftitle={\mytitle},pdfauthor={\byline},pdfkeywords={cubic graphs, circuit double covers, eight-flows, girth}}
\newcommand{\heading}[2]{\pdfbookmark[1]{#2}{sec#1}\par{\color{sea}\sffamily\bfseries\Large #1\enspace #2\par}\smallskip}
\newcommand{\subh}[1]{\par\smallskip{\sffamily\bfseries\large\color{ink}#1\par}\nobreak}
\newcommand{\lbl}[1]{\textcolor{sea}{\sffamily\bfseries #1}}
\newcommand{\panel}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{soft}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\C}{\mathcal C}
\newcommand{\Nz}{\mathcal F}
\newcommand{\EE}{\mathbb E}
\newcommand{\supp}{\operatorname{supp}}

\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\pdfbookmark[1]{Main results}{title}
{\fontsize{21}{25}\selectfont\bfseries\raggedright
Counting circuit double covers of cubic\\graphs of girth at least seven\par}
\smallskip
{\large\sffamily\color{sea}\byline\par}
\smallskip
{\small\textbf{Abstract.} We prove that every connected bridgeless simple cubic graph on $n$ vertices of girth at least seven has more than $2^{n/256}$ circuit double covers. We count each unordered cover once and require that its circuits admit a proper labelling with at most eight labels. If $x$ vertices lie on circuits of length at most six, we obtain the lower bound $2^{(3n+476-262x)/763}$ without a girth assumption. The proof bounds how many lifts of a projected flow a single cover can carry. We combine the bounds in seven directions and use random relabelling to control the contribution of seven-edge circuits.\par}

\heading{1}{Results and scope}
Let $G$ be a finite connected bridgeless simple cubic graph with $n$ vertices, $m=3n/2$ edges and girth $g$. A \emph{circuit} is a connected 2-regular subgraph. A \emph{circuit double cover} is a multiset of circuits in which every edge occurs exactly twice.

Write $\nu(G)$ for the number of these covers on the fixed graph. The circuits are unordered, and we do not identify covers under automorphisms of $G$. Write $\nu_8(G)$ for the number admitting a labelling with eight available labels in which circuits sharing an edge have distinct labels. Each eligible cover counts once, regardless of the number of labellings. Set $L=\log_2\nu_8(G)$.

\panel{\lbl{Theorem 1.} If $g\ge7$, then
\[
       L\ \ge\ \frac{3n+476}{763}\ >\ \frac n{256}.
\]
For every $g$ we also have
\[
       L\ \ge\ \frac{2n-15n/g+11}{7}.
\]
In particular, for $g\ge8$ we obtain $L\ge n/56+11/7$.}

Hu\v{s}ek and \v{S}\'amal~\cite{count} conjecture $\nu(G)\ge2^{n/2-1}$. In version 1 of~\cite[Theorems 1.7 and 1.8]{many} they prove this for 3-edge-colourable graphs and obtain exponential growth for 3-connected cubic graphs of girth at least 16. Theorem 1 gives exponential growth under the weaker assumptions of bridgelessness and girth at least seven. The conjectured exponent and the case of unrestricted girth remain beyond our argument.

\subh{Why directions matter}
The flow construction of~\cite{openai,many} gives labelled covers. A bound on the total number of labellings per cover suffices at girth at least nine by the polynomial argument in Section 8. At girths seven and eight we count the lifts carried by one cover \emph{within a fixed projection}. Section 3 combines seven such comparisons. Sections 4--7 estimate the resulting ranks and allow some vertices on short circuits.

\newpage
\heading{2}{Flows and labelled covers}
Put $A=\FF^3$. A flow on $G$ with values in $A$ assigns a vector to each edge, with sum zero at each vertex. Let $\Nz$ be the set of nowhere-zero such flows. The eight-flow theorem of Jaeger and Kilpatrick~\cite[Theorem 3.4]{many} gives $\Nz\ne\varnothing$. We recall the linear construction of~\cite{openai,many} to make the multiplicities in the proof explicit.

\subh{The graph of a cover}
For a circuit double cover $\C$, let $D$ have one vertex per circuit and one edge per edge of $G$, joining the two circuits that contain it. Put $c=|V(D)|$. At a cubic vertex, each of the three pairs of incident edges occurs in exactly one circuit, since the three pair multiplicities have pairwise sums two. Thus there are no repeated circuits, and the three incident edges give a triangle in $D$. Consecutive triangles along an edge of $G$ share that edge in $D$. In particular $D$ is connected and may have parallel edges.

A proper labelling $\ell:V(D)\to A$ gives the flow $f(e)=\ell(F)+\ell(H)$ for $e=FH$ in $D$. Call such a flow \emph{carried} by $\C$. The triangle property gives conservation. Two labellings giving the same flow differ by a constant since $D$ is connected.

\subh{Prescribing the flow}
Following~\cite[Section 2]{openai} and~\cite[Section 2]{many}, fix a cyclic order $\rho_v$ of the edges at each vertex $v$. For $f\in\Nz$, solve for vectors $t_v\in A$ and bits $\epsilon_e\in\FF$ in
\begin{equation}
 t_u+t_v+\epsilon_e f(e)= f(\rho_u(e))+f(\rho_v(e))\qquad(e=uv).
\end{equation}
At $v$ a corner is a pair of incident edges. Give the corner opposite the third edge $a$ the label $t_v+f(a)$. The two corners on $e$ have different labels, with sum $f(e)$. Equation (1) says that their unordered label pairs agree at the two ends of $e$. The bit specifies which corners match.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small]
\foreach \x/\l/\a/\b in {0/u/a/b,4/v/c/d}{
\draw (\x,0)--({1.35*\x-.70},.72) node[above] {$\a$};
\draw (\x,0)--({1.35*\x-.70},-.72) node[below] {$\b$};
\fill (\x,0) circle (2.3pt) node[below=4pt] {$\l$};}
\draw (0,0)--(4,0) node[midway,below] {$e$};
\draw[sea,very thick] (-.35,.62)--(.12,.25)--(3.88,.25)--(4.35,.62);
\node[sea,above] at (2,.33) {$t_u+f(b)=t_v+f(d)$};
\end{tikzpicture}

{\small\color{mute}One matching of corners. The highlighted passage uses $a,e,c$.}
\end{center}

For each label the used edges have degree zero or two at every vertex. Taking their components gives a circuit double cover carrying $f$. Conversely, in a labelled cover carrying $f$, the label of the corner opposite $a$ plus $f(a)$ is the sum of the three corner labels at $v$, independent of $a$. This recovers $t_v$, and the matching determines the unique bit on each edge. Hence exactly eight solutions of (1) give each cover carrying $f$.

\newpage
\heading{3}{Counting lifts in seven directions}
An \emph{annihilator} of $f$ is an $A$-flow $h$, possibly with zeros, satisfying $h(e)\cdot f(e)=0$ on every edge. Write $a(f)$ for the dimension of their space.

\lbl{Lemma 2.} Each $f\in\Nz$ is carried by exactly $2^{a(f)-3}$ circuit double covers. This follows from~\cite[Observations 2.4, 2.6 and 3.5, Corollaries 2.7 and 2.11]{many}.

\textit{Proof.} The scalar matrix in (1) is square since $3n+m=3m$. Its left kernel consists precisely of the annihilators, by collecting coefficients of the $t_v$ and $\epsilon_e$. To check consistency, the contribution of a vertex $v$ to the pairing of the right side with $h$ is
$\sum_{e\ni v}h(e)\cdot f(\rho_v(e))$.
All six off-diagonal products $h(e)\cdot f(e')$ for distinct incident edges are equal, since the row and column sums vanish and diagonal entries are zero. If some incident $h(e)$ is zero the common value vanishes. Otherwise it is one. Indeed, if it vanished, all three nonzero $h(e)$ would lie on the same line perpendicular to the plane spanned by the three $f(e')$, contradicting conservation. Vertices of degree three in $\supp h$ occur in even number, since all other degrees are zero or two. Thus the pairing vanishes. The right kernel has dimension $a(f)$ as well. Divide by eight as in Section 2.\fin

For each $f$ choose one carrying cover $\C(f)$ and use this same choice in all seven directions. Write $D,c$ for its graph and order. For $0\ne z\in A$ put
\[
 M_z=\{e:f(e)=z\},\quad
 r_z=c-\#\text{components of }(V(D),M_z),\quad R=\sum_{z\ne0}r_z .
\]
Isolated vertices count. Each $r_z$ is the binary incidence rank. We take expectations over the uniform distribution on $\Nz$.

\panel{\lbl{Lemma 3.}\quad $7L\ge 2n+14+\EE[R-7c]$.}

\textit{Proof.} Fix $z$ and project to $A/\langle z\rangle$. The change of flow in~\cite[Observation 3.6]{many} yields the fibre count in~\cite[Lemma 4.2, (8)]{ulyanov} after a change of basis. Indeed, in a nonempty fibre the zero set of the projection is $M_z$. Every lift has value $z$ there, and both choices elsewhere are nonzero. The lifts of the projection of $f$ are exactly $f+zx$ for binary cycles $x$ of $G-M_z$. Thus the fibre size is $2^b$, where $b=n/2-|M_z|+\kappa(G-M_z)$ and $\kappa$ counts components, including isolated vertices.

Fix a cover carrying a lift and translate its labels to be zero on one fixed circuit. Connectivity of $D$ determines the projected labels. The difference between two labellings is a bit times $z$ at each circuit. The bits agree across every edge of $M_z$ since its value stays $z$. Conversely, adding $z$ on any subset of components of $(V(D),M_z)$ avoiding the fixed circuit preserves every value on $M_z$ and every nonzero projection off $M_z$. Distinct choices give distinct flows by normalization. Hence the cover carries exactly $2^{c-1-r_z}$ lifts. At most that many choose it.

Put $q_z=b-c+1+r_z$, using the chosen cover of each flow. The sum of $2^{q_z}$ over lifts choosing one cover is at most $2^b$. Summing over covers and dividing by $2^b$ bounds the fibre mean by $\nu_8(G)$. Weighting fibres by size and applying Jensen's inequality gives $2^{\EE q_z}\le\EE 2^{q_z}\le\nu_8(G)$. Since $\kappa\ge1$ and $\sum_z|M_z|=3n/2$,
\[
 7L\ge\EE\sum_{z\ne0}q_z\ge 7(n/2+2)-3n/2+\EE[R-7c].
\]
This proves the lemma.\fin

\newpage
\heading{4}{Rank and relabelling}
\subh{A first bound without relabelling}
Use the connected traversal of $G$ from~\cite[Observation 3.9]{many}, tracking ranks as triangles are added to $D$. The first triangle contributes three to $R$, since its three edge values are distinct. Each later triangle shares an edge with an earlier one. If it introduces a new vertex of $D$, its two edges to the old vertices increase the ranks in two different directions by one each. Counting all $c-3$ new vertices gives
\[
 R\ge 3+2(c-3)=2c-3.
\]
Since $\sum_{F\in\C}|F|=3n$, we have $c\le 3n/g$. By Lemma 3,
\[
 7L\ge 2n+11-5\EE c\ge 2n+11-15n/g .
\]
This proves the second bound in Theorem 1. At $g=7$ the coefficient of $n$ is negative. We now refine the rank estimate.

\subh{Circuits seeing few different labels}
Fix one properly labelled cover with labels in $A$. For $F\in V(D)$ let $k(F)$ be the number of different labels on its neighbours. Consecutive edges of $F$ lead to differently labelled neighbours, by the triangle property. In particular $k(F)\ge2$. Define
\[
 p(F)=
 \begin{cases}
  1 & k(F)=2,\\
  1/5 & k(F)=3,\\
  0 & k(F)\ge4,
 \end{cases}
 \qquad
 P=\sum_F p(F).
\]

\panel{\lbl{Lemma 4.} For every such labelled cover, $P\le L+4$.}

\textit{Proof.} Permute the eight label names uniformly, obtaining a proper labelling with induced flow $f'$. The probability that the labels on $F$ and all its neighbours lie in an affine plane in $A$ is $p(F)$. Indeed, any three different points determine a plane of size four. With four distinct labels the last must hit one specified point among the remaining five. Five or more labels cannot fit.

For each successful $F$, choose a nonzero vector $u_F$ perpendicular to the direction space of that plane. The flow equal to $u_F$ on $F$ and zero elsewhere annihilates $f'$, since the differences of labels across the edges of $F$ lie in that direction space.

If $s$ circuits succeed, these flows have rank at least $s-1$. In a dependence, assign to each vertex of $D$ its coefficient times $u_F$, using zero at the other vertices. Along every edge these vectors agree, so all are constant. A nonzero dependence must therefore take every circuit with coefficient one. By Lemma 2,
\[
    L\ge a(f')-3\ge s-4 .
\]
Taking the mean gives the result. The flow $f'$ need not choose this cover under the rule of Section 3. Lemma 2 counts every cover carrying $f'$.\fin

\newpage
\heading{5}{A local estimate for the ranks}
Return to a chosen cover carrying $f$. For a vertex $F$ of $D$, write $d_F=|F|$ for its degree with multiplicity. For $z\ne0$ let $k_z(F)$ count its \emph{distinct neighbours} joined to it by edges of $M_z$. Several edges joining the same two vertices have the same value. Define
\[
    w(F)=\sum_{z\ne0}\frac{k_z(F)}{k_z(F)+1},
    \qquad W(F)=w(F)+\frac{25}{12}p(F).
\]
The number of nonzero summands in $w(F)$ is $k(F)$.

\lbl{Lemma 5.} We have $R\ge\sum_F w(F)$.

\textit{Proof.} Order $V(D)$ uniformly at random. For each direction $z$, from each vertex having an earlier neighbour in that direction select one such edge. The selected edges form a forest, since the last vertex of a cycle would have to select both incident edges of that cycle. Their number is at most $r_z$. The probability of selecting an edge at $F$ is $k_z(F)/(k_z(F)+1)$. Sum and take expectations.\fin

\subh{The seven-edge calculation}
For every $F$ we have $w(F)\ge k(F)/2$, whence
\begin{equation}
 W(F)\ge 23/12 .
\end{equation}
The smallest of the three bounds occurs at $k(F)=3$, giving $3/2+5/12$.

Suppose now that $d_F=7$. Let $m_z$ count all incidences of value $z$ at $F$, including repetitions. Around the circuit consecutive values differ. Hence $m_z\le3$, $\sum_z m_z=7$ and at least three entries are positive. Put
\[
     t_F=7-\sum_z k_z(F).
\]
Replacing $m_z$ by $k_z(F)$ in $m_z/(m_z+1)$ loses at most $1/6$ for each deleted repetition, since the last copy is retained. The table minimises the sum before these deletions.
\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}clcc@{}}
\toprule
$k(F)$ & Minimising positive counts & $\sum_z m_z/(m_z+1)$ & Added term\\
\midrule
3 & $3,3,1$ & $2$ & $5/12$\\
4 & $3,2,1,1$ & $29/12$ & $0$\\
$\ge5$ & at least five positive & $\ge5/2$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The increments of $j/(j+1)$ decrease with $j$, so concentrating the counts up to three minimises the sum at fixed support size. In particular,
\panel{\lbl{Lemma 6.} For each seven-edge circuit $F$,
\[
 W(F)\ge \frac{29}{12}-\frac{t_F}{6}.
\]}

\newpage
\heading{6}{Paying for repeated neighbours}
Call a vertex of $G$ \emph{exceptional} if it belongs to any circuit of $G$ of length at most six. Write $x$ for their number. A seven-edge circuit is \emph{clean} if it contains no exceptional vertex. At girth at least seven, every seven-edge circuit is clean.

\lbl{Lemma 7.} If a clean seven-edge circuit $F$ and another circuit $H$ of the cover share $j\ge2$ edges, then $j\le3$ and $|H|\ge5j$. Consequently
\begin{equation}
 \sum_{F\ {\rm clean},\,|F|=7} t_F/6
 \ \le\ \sum_{H:\,|H|\ge10}|H|/9 .
\end{equation}

\textit{Proof.} Two circuits meeting at a vertex share an edge there, since the graph is cubic. They cannot share two consecutive edges, since each pair at a vertex occurs only once. Thus their common edges form a matching on $F$, of size at most three. Between successive common edges in the cyclic order of $H$, each intervening path has its internal vertices off $F$. Its distinct endpoints can be joined along $F$ by at most three edges. If the path had length at most three, this would give a circuit of length at most six meeting $F$. Simplicity rules out a second edge parallel to an edge of $F$. Each of the $j$ paths therefore has length at least four. Adding the shared edges gives $|H|\ge5j$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,font=\small]
\foreach \i in {0,...,6} \coordinate (v\i) at (90-360*\i/7:1.62);
\draw[ink] (v0) \foreach \i in {1,...,6}{--(v\i)} --cycle;
\draw[line width=2.3pt,clay] (v0)--(v1) (v3)--(v4);
\draw[sea,very thick] (v1)--(1.92,1.20)--(2.55,.95)--(2.90,-.23)--(2.25,-1.53)--(v3);
\draw[sea,very thick] (v4)--(-2.25,-1.53)--(-2.9,-.23)--(-2.55,1.25)--(v0);
\foreach \i in {0,...,6} \fill (v\i) circle (2.4pt);
\foreach \pt in {(1.92,1.20),(2.55,.95),(2.90,-.23),(2.25,-1.53),(-2.25,-1.53),(-2.9,-.23),(-2.55,1.25)} \fill[sea] \pt circle(2.3pt);
\node at (0,0) {$F$};
\node[anchor=west,sea] at (3.15,.38) {$H$ outside $F$};
\node[anchor=west,clay] at (3.15,-.38) {shared edges};
\end{tikzpicture}

{\small\color{mute}Schematic of the gap argument. Each exterior path must have length at least four.}
\end{center}

A neighbour $H$ occurring $j$ times contributes $(j-1)/6$ to $t_F/6$. For $j=2,3$ this is at most $j/9$. Charge at most $1/9$ to each of the shared edges on $H$. Each edge belongs to exactly two circuits, so no edge of $H$ receives this charge twice. This proves (3).\fin

\subh{Available contribution of long circuits}
The coefficient needed in the summation is $55/84=2/3-1/84$. For $d\ge8$, (2) gives
\[
 W(F)+\frac{55}{84}d-7\ \ge\
 \begin{cases}
  0 & d=8,9,\\
  d/9 & d\ge10
 \end{cases}
 \qquad(d=d_F).
\]
It suffices to check $d=8$ and $d=10$, since both differences increase with $d$. The second line absorbs the entire right side of (3).

\newpage
\heading{7}{Summation and short circuits}
The following form includes the first assertion of Theorem 1.

\panel{\lbl{Theorem 8.} If $x$ vertices of $G$ lie on circuits of length at most six, then
\[
 \log_2\nu_8(G)\ge\frac{3n+476-262x}{763}.
\]
Thus $\nu_8(G)$ grows exponentially in any family with $\limsup_{n\to\infty}x/n<3/262$.}

\textit{Proof.} For each circuit of the chosen cover set
\[
   B(F)=W(F)+\frac{55}{84}d_F-7 .
\]
For a clean seven-edge circuit, $55\cdot7/84=55/12$, so Lemma 6 gives $B(F)\ge-t_F/6$. By Section 6 the sum over all clean seven-edge circuits and all longer circuits is nonnegative.

For a seven-edge circuit meeting an exceptional vertex, (2) gives $B(F)\ge-1/2$. For $3\le d_F\le6$, every vertex on $F$ is exceptional. By (2) the deficit per vertex on such a circuit satisfies
\[
 -\frac{B(F)}{d_F}
 \le \frac{7-23/12}{d_F}-\frac{55}{84}
 \le \frac{61}{36}-\frac{55}{84}=\frac{131}{126}.
\]
The last bound uses $d_F\ge3$. Assign $131/126$ to each incidence of an exceptional vertex with a circuit of the cover. One such incidence suffices for any remaining seven-edge circuit since $131/126>1/2$. Each vertex lies on exactly three circuits, so $\sum_F B(F)\ge-131x/42$.

Using Lemma 5 and $\sum_F d_F=3n$ gives the pointwise inequality
\begin{align*}
 R-7c+2n
 &\ge \sum_F \left(W(F)+\frac23d_F-7\right)-\frac{25}{12}P\\
 &=\sum_F B(F)+\frac n{28}-\frac{25}{12}P\\
 &\ge \frac n{28}-\frac{131x}{42}-\frac{25}{12}(L+4),
\end{align*}
where the last step uses Lemma 4. This holds for every $f$ and every choice of carrying cover. Lemma 3 therefore yields
\[
 7L\ge 14+\frac n{28}-\frac{131x}{42}-\frac{25}{12}(L+4).
\]
Moving the term in $L$ to the left gives $(109/12)L\ge n/28+17/3-131x/42$. Multiplication by $84$ gives the assertion.\fin

\subh{The limit of the local estimate}
For girth at least seven, $x=0$ and $3/763>1/256$. At length six, a circuit with six distinct neighbours in four directions of multiplicities $3,1,1,1$ has $W(F)=9/4$ and $W(F)+2d_F/3-7=-3/4$. This deficit concerns the local estimate. It leaves open whether a different choice of covers or an average over flows can handle graphs with many six-edge circuits.

\newpage
\heading{8}{A comparison via the Alon--F\"uredi theorem}
For larger girth one can combine the Alon--F\"uredi theorem with the estimate on labellings in~\cite[Observation 3.9]{many}. We give the calculation to identify the range in which counting lifts within a projection improves on this comparison.

\panel{\lbl{Proposition 9.} Under the hypotheses of Section 1,
\[
 L\ge\left(\frac{\log_2 7}{3}-\frac{3\log_2 6}{g}\right)n
        +\frac{\log_2 7}{6}+2\log_2 6.
\]}

\subh{Counting nowhere-zero flows on a grid}
Identify the additive group of the field $\mathbb F_8$ with $A$. Fix a spanning tree $T$ of $G$. Prescribe the values $X_1,\ldots,X_r$ of the $r=m-n+1=n/2+1$ edges outside $T$. These determine a unique flow. For each $e\in T$ the value $\ell_e(X)$ on $e$ is the sum of the values on the non-tree edges crossing the cut of $T-e$. Indeed, conservation determines tree-edge values successively from the leaves, and summing conservation on either side of the cut gives the formula.

Restrict each $X_i$ to the seven-element set $S=\mathbb F_8\setminus\{0\}$. The polynomial
\[
 Q(X)=\prod_{e\in T}\ell_e(X)
\]
has degree at most $n-1$. Its nonzero evaluations on $S^r$ correspond bijectively to $\Nz$, which is nonempty by the eight-flow theorem. The Alon--F\"uredi theorem in the form of~\cite[Theorem 1.1]{grid} bounds $|\Nz|$ below by the minimum of $\prod_i y_i$ over integers $1\le y_i\le7$ with $\sum_i y_i=7r-\deg Q$. Concavity gives $\log_7 y\ge(y-1)/6$ on $[1,7]$. Hence
\[
 |\Nz|\ge 7^{r-\deg Q/6}\ge7^{r-(n-1)/6}=7^{n/3+7/6}.
\]

\subh{How many flows can one cover carry?}
By Lemma 2 every flow in $\Nz$ has a carrying cover. For a fixed cover, take the connected traversal of Section 4. Normalize the label of one circuit of the first triangle to zero by translation. The other two labels have at most $7\cdot6$ choices. Each new circuit meets two previously labelled circuits with distinct labels, so it has at most six choices. Thus at most $7\cdot6^{c-2}$ flows are carried by this cover. As $c\le3n/g$, we obtain
\[
 \nu_8(G)\ge\frac{7^{n/3+7/6}}{7\cdot6^{3n/g-2}}.
\]
Taking logarithms proves Proposition 9.\fin

At $g=9$ the coefficient of $n$ is $\log_2(7/6)/3>1/21$. The difference from $(2-15/g)/7$ increases with $g$, so Proposition 9 gives the stronger bound for all $g\ge9$. At $g=7,8$ its coefficient is negative. Theorem 1 gives positive coefficients $3/763$ and $1/56$ in these two cases.

\newpage
\heading{9}{Finite checks and references}
\subh{Enumeration on four graphs}
We enumerated simple circuits and then exact covers of the unordered pairs of incident edges at each vertex. By Section 2 this counts circuit double covers directly. All covers in the table admit a proper labelling with at most eight labels.

\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lrrr@{}}
\toprule
Graph & Vertices & Circuit double covers & Nowhere-zero $A$-flows\\
\midrule
$K_4$ & 4 & 2 & 210\\
$K_{3,3}$ & 6 & 8 & 1,092\\
Cube & 8 & 26 & 5,712\\
Petersen graph & 10 & 52 & 28,560\\
\bottomrule
\end{tabular}
\end{center}

We enumerated nowhere-zero flows using triples of binary cycles. A cover carries a flow precisely when each coordinate is a cut of $D$, viewed on $E(G)$. Indeed, the three cuts assign three bits to every circuit, and nonzero edge values ensure a proper labelling. This test, independent of (1), verified Lemma 2 for every flow above. Grouping the flows by projection in each direction verified the fibre sizes and the counts for each carrying cover in Lemma 3.

\subh{Local estimates and larger graphs}
For each $k=2,\ldots,7$ we checked the plane probability by all $8!$ permutations. With the first position fixed, we obtained 162 proper cyclic words of length seven up to renaming. Of 967 choices of distinct-neighbour counts across these words, 77 attained equality in Lemma 6.

On each of the McGee and Tutte--Coxeter graphs we sampled 200 distinct flows and solved (1) once per flow. We checked the ranks, Lemma 6 on all 436 occurrences of seven-edge circuits, the lengths in Lemma 7 and the summed inequalities. These samples do not exhaust the covers. The proofs use no computation.

\panel{\lbl{AI use.} OpenAI Codex developed the argument, searched the literature, wrote the manuscript and ran the tests. A separate AI agent reviewed an earlier draft and checked the comparison in Section 8. The paper has had no human peer review or formal verification.}

\end{document}